\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Moments of modular fractions and the Brun--Titchmarsh inequality for almost all moduli},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}

\newcommand{\cR}{\mathcal R}

\newcommand{\cB}{\mathcal B}

\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}

\newcommand{\ov}{\overline}

\newcommand{\bn}{\mathbf n}
\newcommand{\bh}{\mathbf h}
\newcommand{\bd}{\mathbf d}

\newcommand{\as}{\asymp}
\newcommand{\ls}{\lesssim}

\newcommand{\varr}{\operatorname{Var}}
\newcommand{\Mstar}{\mathop{\max\nolimits^{*}}}
\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Moments of modular fractions and the\\[3pt]
Brun--Titchmarsh inequality for almost all moduli\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $Q=X^\omega$ with $1/2\le\omega<1$ fixed. For all but
$O(QX^{-\delta})$ integers $q\in(Q,2Q]$, we obtain
\[
  \pi(X;q,a)\le
  \left(\frac{2}{1-\omega}-\frac{2}{5\omega-1}+\eps\right)
                    \frac{X}{\ph(q)\log X}
\]
simultaneously for all reduced residue classes $a$.
Here $\eps>0$ is arbitrary and $\delta=\delta(\omega,\eps)>0$.
The constants before relaxation are $8/3$ at the square root
and $36/7$ at $\omega=2/3$. A choice of moment gives a sharper
piecewise bound. We also obtain lower bounds for integers
without small prime factors in the same classes.

The proof estimates even moments of exponential sums over
fractions $h/n$ modulo $q$, with weights of bounded variation
in $h$ that can vary freely with $n$. For $k\ge2$ the two
summation intervals may be chosen at each modulus and residue. After the zero residue is
removed, the bound has the size of the diagonal, up to arbitrarily
small powers, for the $2k$-th moment when $H\le N$ and $N^k\le Q$.
For pairwise coprime denominators we change to the complementary
divisor and retain a real frequency in the moment of order $2k-2$.
For shared primes we use the reduction in length forced by
divisibility on at least two denominators.
\end{abstract}
\tableofcontents
\clearpage
\section{How many primes can a single class contain?}
\label{sec:primes}

For each integer $q$ near $X^{2/3}$, choose the residue class
coprime to $q$ that contains the most primes up to $X$. How
large can this count be relative to $X/(\ph(q)\log X)$?
The classical Brun--Titchmarsh inequality gives a factor
$6+o(1)$ for every $q$ in the range. If we allow a set of
exceptions of power-saving size, the argument below gives
$36/7+\eps$. The class can be chosen after inspecting the
primes, independently at each modulus.

Write $q\sim Q$ for $Q<q\le 2Q$. An interval $I$ has length
$|I|$ and we put
\[
  \pi(I;q,a)=\#\{p\in I:p\ \text{prime},\ p\equiv a\bmod q\},
  \qquad B_q(I)=\frac{|I|}{\ph(q)\log X}.
\]
We use $\pi(X;q,a)$ when $I=(0,X]$. Let $1/2\le\omega<1$.
Choose an integer $k\ge2$ by
\begin{equation}\label{eq:k}
             \frac{k}{k+2}\le\omega\le\frac{k+1}{k+3}
\end{equation}
and set
\begin{equation}\label{eq:level}
 \mu_k=\frac{k-(k+1)\omega}{k-1},\qquad \nu_k=\frac{\omega}{k},
 \qquad
 \cD=\mu_k+\nu_k=1-\omega+\frac{\mu_k}{k}.
\end{equation}
At a common endpoint the two choices give the same $\cD$.

\begin{thm}\label{th:BT}
Fix $\omega\in[1/2,1)$ and $\eps>0$, and put $Q=X^\omega$.
There exists $\delta=\delta(\omega,\eps)>0$ such that, for
all sufficiently large $X$, all but $O_{\omega,\eps}(QX^{-\delta})$
integers $q\sim Q$ satisfy
\begin{equation}\label{eq:primebound}
        \pi(I;q,a)\le \left(\frac2{\cD}+\eps\right) B_q(I)
\end{equation}
for every reduced residue class $a\bmod q$ and every interval
$I\subset[0,X]$ with $|I|\ge X^{1-\delta}$. The coefficient satisfies
\begin{equation}\label{eq:curve}
       \frac2{\cD}\le \frac2{1-\omega}-\frac2{5\omega-1}
                           < \frac2{1-\omega}-\frac12 .
\end{equation}
\end{thm}

The exceptional set is small enough to give the same conclusion
for a proportion tending to one of the primes $q\sim Q$.
There is no factorization hypothesis on $q$. The exponent
$\delta$ can depend on the chosen moment. In particular,
\eqref{eq:curve} is a comparison of constants for fixed $\omega$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\omega$ & $k$ & $\mu_k$ & $\nu_k$ & $\cD$ & $2/\cD$ & $2/(1-\omega)$\\
\midrule
$1/2$ & 2 & $1/2$ & $1/4$ & $3/4$ & $8/3$ & $4$\\
$51/100$ & 2 & $47/100$ & $51/200$ & $29/40$ & $80/29$ & $200/49$\\
$8/15$ & 2 & $2/5$ & $4/15$ & $2/3$ & $3$ & $30/7$\\
$3/5$ & 3 & $3/10$ & $1/5$ & $1/2$ & $4$ & $5$\\
$2/3$ & 4 & $2/9$ & $1/6$ & $7/18$ & $36/7$ & $6$\\
$7/10$ & 4 & $1/6$ & $7/40$ & $41/120$ & $240/41$ & $20/3$\\
$3/4$ & 6 & $3/20$ & $1/8$ & $11/40$ & $80/11$ & $8$\\
$9/10$ & 18 & $9/170$ & $1/20$ & $7/68$ & $136/7$ & $20$\\
\bottomrule
\end{tabular}
\caption{Sieve exponents and coefficients before the addition of $\eps$.
The last column is the classical coefficient for individual moduli.}
\label{tab:values}
\end{table}

\subsect{An estimate for the excess}
Write $u_+=\max(u,0)$. A star on a maximum over $a\bmod q$
restricts it to the reduced classes. The theorem gives, for some
$c>0$ depending on $\omega,\eps$,
\begin{equation}\label{eq:excess}
 \sum_{q\sim Q}\Mstar_{a\bmod q}\ \sup_{I\subset[0,X]}
   \left(\pi(I;q,a)-\left(\frac2{\cD}+\eps\right)B_q(I)\right)_+
                   \ll_{\omega,\eps} X^{1-c}.
\end{equation}
Indeed, use the number of integers in the progression on the
exceptional moduli and on intervals shorter than $X^{1-\delta}$.
Their combined cost is $O(X^{1-\delta}+Q)$. The order of the
maximum and the sum matters here. There is also a substantial
difference between \eqref{eq:excess} and an estimate for the mean
absolute error in the prime number theorem for progressions.
The latter must detect both a shortage and an excess of primes
relative to coefficient one.

\subsect{What the same sieve gives from below}
Let $P^-(n)$ denote the least prime divisor of $n>1$ and
$\Omega(n)$ the number of prime factors counted with multiplicity.

\begin{thm}\label{th:rough}
With the parameters of Theorem~\ref{th:BT}, fix
$\cD/3\le z<\cD/2$. Allowing $\delta$ and the implied constant
to depend also on $z$, we may require the same moduli to satisfy
\begin{equation}\label{eq:rough}
 \#\{n\in I:n>1,\ n\equiv a\bmod q,\ P^-(n)\ge X^z\}
 \ \ge \left(\frac2{\cD}\log\left(\frac{\cD}{z}-1\right)
                    -\eps\right)B_q(I)
\end{equation}
for all the classes and intervals in that theorem.
\end{thm}

For $1/2\le\omega<8/15$, one can take $z=1/3$.
Apart from a possible cube at $X$, the integers counted then
satisfy $\Omega(n)\le2$. At $\omega=1/2$ and $\omega=51/100$
the coefficients before relaxation are respectively
\[
      \frac83\log(5/4)>0.595,\qquad
      \frac{80}{29}\log(47/40)>0.4448 .
\]
An entire lower bound of this kind could be accounted for
by products of two primes. The sieve does not distinguish
those products from primes in \eqref{eq:rough}.

\subsect{Where the exponents come from}
For a positive integer $d$ coprime to $q$, the number of
multiples of $d$ in the progression in $I$ differs from
$|I|/(qd)$ by at most one. Summing this bound up to
$d\le X^{1-\omega}$ already costs the order of the expected
number of integers in the progression. To go further, we use
Iwaniec's linear sieve with a bilinear remainder~\cite{IwLS}.
We can then write the divisor as $d=mn$ with separate coefficients.
We shall take
\[
        M=X^{\mu_k-\sigma},\qquad N=X^{\nu_k-\sigma},
             \qquad m\le M,\quad n\le N
\]
for a sufficiently small fixed $\sigma>0$. The exponent $\omega$
governs the moduli of the progressions. The exponent $\cD$
governs the product of the two sieve lengths.

After Poisson summation in the multiple of $mn$, the
frequencies have natural length $H=MNQ/X$ on a block of
the indicated sizes. We keep the coefficient of $n$ common
to the moduli, and may choose the coefficient of $m$ separately
for every $q$. The residue class $a$ then enters as a point
$x=a\ov m\bmod q$ at which a sum over $h,n$ is evaluated.
For fixed $q$ and $a$ these points are distinct as $m$ ranges
over integers coprime to $q$ up to $M$, since $M\le Q<q$.
This is the step that will preserve the maximum over $a$.

\par\Needspace{6.5\baselineskip}
\section{An even moment of modular fractions}
\label{sec:fractions}

Put $e(t)=\exp(2\pi i t)$ and $e_q(t)=e(t/q)$. A bar on an
integer in a phase denotes its multiplicative inverse modulo
the indicated modulus. For each denominator $n$ we allow a separate row
of complex weights $a_{n,h}$ on the numerators. The rows
are common to all moduli and residues. For a finitely
supported sequence $b$ on $\Z$ put
\[
        \varr(b)=\sup_h|b_h|+\sum_{h\in\Z}|b_{h+1}-b_h|.
\]
Assume that $\varr(a_{n,\cdot})\le1$ for each $n$ and
$a_{n,h}=0$ unless $0<|h|\le H$. For intervals $I,J$ let
\[
  S_{q,I,J}(x)=\sum_{\substack{n\sim N,\ n\in J\\(n,q)=1}}
                \sum_{h\in I} a_{n,h} e_q(xh\ov n).
\]
Here and below $n\sim N$ means $N<n\le2N$. One may
include the left endpoint in this range as well.
For example one may take $a_{n,h}=\beta_n\ind_{h\in I_n}/3$
with $|\beta_n|\le1$ and arbitrary fixed subintervals
$I_n\subset[1,H]$. This permits the intersection of $I_n$
with a further interval $I$ chosen after $q,x$ are known.

\begin{thm}\label{th:moment}
For every integer $k\ge2$, $1\le H\le N\le Q$, $Q\ge2$,
and $\eps>0$, we have
\begin{equation}\label{eq:moment}
  \sum_{q\sim Q}\frac1q\sum_{\substack{x\bmod q\\x\ne0}}
        \sup_{I,J} |S_{q,I,J}(x)|^{2k}
    \ll_{\eps,k} Q^\eps (HN)^k\left(Q+\frac{N^{2k}}Q\right).
\end{equation}
At $k=1$ the same assertion holds with $I=\R$ and the
supremum taken over $J$.
\end{thm}

All nonzero residues occur in \eqref{eq:moment}, including
those of small additive order. The zero residue plays a
different role. For example, take $H=N=Q^{1/k}$, $a_{n,h}=\ind_{1\le h\le H}/3$.
For prime moduli in the range and both intervals unrestricted, the contribution from
$x=0$ alone would be $\gg (HN)^{2k}/\log Q$. This has size
$Q^4/\log Q$, whereas \eqref{eq:moment} is $\ll Q^{3+\eps}$.
One must keep the subtraction of the zero residue through
the change of modulus.

\subsect{How the moment enters the sieve}
If $k\ge2$, $1\le H\le N$, $1\le M\le Q$ and $N^k\le Q$, the distinctness of the
points $a\ov m$ and H\"older's inequality give
\begin{equation}\label{eq:sample}
 \sum_{q\sim Q}\Mstar_{a\bmod q}
     \sum_{\substack{m\le M\\(m,q)=1}}\sup_{I,J}|S_{q,I,J}(a\ov m)|
 \ll_{\eps,k}
 Q^\eps (QM)^{1-1/(2k)}\big(Q^2(HN)^k\big)^{1/(2k)} .
\end{equation}
At $H=MNQ/X$, the $2k$-th power of the right side without
$Q^\eps$, divided by $(QMN)^{2k}$, is
\begin{equation}\label{eq:powerintro}
                 \frac{M^{k-1}Q^{k+1}}{X^k}.
\end{equation}
Poisson summation supplies the prefactor $X/(QMN)$.
Thus a power saving over $X$ requires a power saving over one
in \eqref{eq:powerintro}. This explains the two exponents
in \eqref{eq:level}. For example, at $Q=X^{2/3}$ the
eighth moment allows $M$ just below $X^{2/9}$ and $N$
just below $X^{1/6}$. The sieve then has level just below
$X^{7/18}$. Section~\ref{sec:progressions} proves the
remainder estimate, including the varying lengths and the
passage to intervals.

\subsect{Two roles of a common divisor}
Consider the fourth moment and the four fractions in
\[
       \frac35+\frac37-\frac38-\frac49
                       =\frac{527}{2520}=\frac{31\cdot17}{2520}.
\]
The denominators are pairwise coprime. The relation modulo
$31$ can equally be read as a relation modulo $17$ after
interchanging the divisor and its complement. For a varying
list of fractions, the complementary modulus is typically
bounded by a constant times $HN^3/Q$. The difficulty is that
the indicator of the original range of moduli now couples all
four fractions through their real sum. A Fourier integral
will separate them. In the moment this substitution also changes the contribution
removed at the zero residue. We estimate the difference of two
harmonic sums before applying a pointwise bound to two factors.
We keep the integral in the second moment of the remaining
two.

There is a second possibility. If a prime divides two
denominators, the numerator over the product of the
denominators is divisible by that prime. The complementary
modulus need no longer be coprime to every denominator.
We deal with these terms before making the interchange.
Requiring a common prime $p$ shortens each of two denominator
sums by a factor $p$. At the scale of the square root of
the length this pays $p^{-1}$ in the product. A small power
of the length reserved in the proof makes the sum over large
$p$ convergent. Small primes are put back at the end.

\subsect{Organization of the proof}
Section~\ref{sec:prior} places the two estimates in context.
We formulate the moment with a real variable in
Section~\ref{sec:real}. Two bounds from geometric
sums in Section~\ref{sec:pointwise} are used throughout
the induction. Sections~\ref{sec:switch} and~\ref{sec:shared}
treat the two cases above. In Section~\ref{sec:return} we
deduce Theorem~\ref{th:moment}. The last two sections pass
from modular fractions to Theorems~\ref{th:BT} and~\ref{th:rough}.

\par\Needspace{6.5\baselineskip}
\section{Comparison with earlier estimates}
\label{sec:prior}

\subsect{Bounds for individual moduli}
The classical reference point in Table~\ref{tab:values}
is the Brun--Titchmarsh bound of Montgomery and
Vaughan~\cite{MV}, with denominator $\ph(q)\log(X/q)$
and numerator $2X$. There is an extensive literature on
improving this coefficient for individual moduli. For the
ranges and hypotheses see in particular Xi and
Zheng~\cite[Table~1 and Theorems~1.1--1.4]{XZbtI}.
Iwaniec~\cite[Theorem~6]{IwBT} gives the coefficient
$8/(6-7\omega)$ in particular for $1/2\le\omega<2/3$,
with value $16/5$ at $1/2$. For prime moduli, Xi and
Zheng~\cite[Theorem~1.1]{XZbtII} obtain $480/151$
at $1/2$. Their estimate applies to every prime modulus
in its range. Our $8/3$ at $1/2$ allows an exceptional set.

For $\omega$ close to one, compare the bounds of
Friedlander and Iwaniec~\cite{FIbt} and Bourgain and
Garaev~\cite[Theorem~4]{BGrr}. The latter gives
$(2-c(1-\omega)^2)/(1-\omega)$ for some absolute $c>0$,
again for individual moduli. In \eqref{eq:curve} the
additive improvement over $2/(1-\omega)$ stays bounded
away from zero as $\omega$ increases to one.

Our use of a bilinear sieve remainder followed by Poisson
summation in a free multiple follows the setup of
Xi and Zheng~\cite[Section~2, (2.4)]{XZbtII}. After the first
Poisson summation their argument passes to sums of
Kloosterman sums at a prime modulus. Here we average a
higher moment in the original modulus and change the
modulus inside the moment. The coefficient on the sieve
variable $n$ must remain common to the moduli in this
step. We use the independence statement in Iwaniec's
original theorem~\cite{IwLS} for exactly this reason.

\subsect{The position of the maximum}
For a fixed nonzero integer $a$, average bounds over $q$
can come much closer to the expected count. See Iwaniec
\cite[Theorem~10]{IwBT}, Baker and Harman~\cite{BH}
and Li~\cite{LiShift,Li}, in particular the majorant and
minorant of \cite[Theorem~2.1]{Li}. Karalis and Cleveland
\cite[Theorem~1.1]{KC} announce a relative error tending
to zero for each fixed $a$ for almost all moduli in
dyadic blocks up to $X^{1-\eps}$. The exceptional sets
in a fixed-class assertion may vary with $a$.
The conjecture of Elliott and Halberstam~\cite{EH} would
give control about the expected count with a maximum
inside the sum over moduli and arbitrary logarithmic
savings.

There is also a tradeoff between the precision of the
approximation and the family of moduli. At the single
exponent $0.50001$, \cite[Theorem~1.1]{Fifths} gives
two-sided bounds within half a per cent of the expected
count in all reduced classes for a family of lower
density greater than $0.5002$. Theorem~\ref{th:BT}
covers a proportion tending to one at every fixed exponent
in its range, including within the prime moduli, with
a one-sided estimate. For convolutions, \cite[Theorem~1.1]{Numerators}
treats a coefficient of bounded mean square convolved with
an interval, at equal lengths, up to $X^{35/69-\eps}$.
Theorem~\ref{th:bilin} here has two coefficients as well
as a free interval, with different length conditions.

\subsect{Fractions}
For the additive energy of rational numbers of bounded
denominator with a prescribed bound on the number of
numerators per reduced denominator, see Bloom and
Maynard~\cite[Theorem~2]{BME}. This concerns exact
equalities in the rationals. For reciprocal sums modulo
a fixed integer, see Bourgain and Garaev~\cite[Theorem~1]{BGrr}.
In bilinear and trilinear forms with Kloosterman fractions,
one encounters a fixed numerator or a separate sequence on
the numerator. See Duke, Friedlander and Iwaniec~\cite{DFIfr},
Bettin and Chandee~\cite{BCfractions} and, for more recent
estimates, Pascadi~\cite[Theorems~1.1 and~1.2]{PascadiFractions}.

In \eqref{eq:moment} the weights on the numerators may
depend on the denominator, with bounded variation on
each row. This restriction is used in Lemma~\ref{lem:point}.
The removal of $x=0$ makes it possible to give a bound
on the scale of the diagonal even when the uncentered
congruence count is much larger. If one simply charges
each nonzero integer $\Delta$ in the expanded moment by
its number of divisors, the bound for those terms is
$Q^{o(1)}(HN)^{2k}$. This suffices when $(HN)^k\le Q$.
The distinction between that condition and $N^k\le Q$
is substantial when $H$ is large.

\par\Needspace{6.5\baselineskip}
\section{A real frequency in the moment}
\label{sec:real}

The change of modulus takes place after expanding a moment.
For the moment of order $2k$, each tuple of numerators
and denominators contributes a real number
\[
           y=\sum_{i=1}^{2k}\frac{Nh_i}{Hn_i},
\]
where the signs coming from the conjugates have been
absorbed in the $h_i$. We need an estimate when $y$ is
restricted to a small neighborhood of zero. We impose that
restriction by integrating a real character against a
nonnegative weight before opening the moment. The positivity
will allow a second induction argument on the denominator sums.

\subsect{Parameters}
We need some control on shorter intervals of numerators
to put the maximum over $I$ inside the moment. To this
end, distinguish the length $Z$ of an interval from the
height $H$ of its elements. Allow
\begin{equation}\label{eq:domain}
  1\le Z\le N,\qquad Z\le H,\qquad Q\ge 1/2,\qquad T\ge1,
  \qquad Y=2+Q+H+N+T .
\end{equation}
For each row of weights as in Section~\ref{sec:fractions},
assume that its support lies in some real interval of length
at most $Z$. This interval may depend on $n$. We allow $H>N$
in this section and in the induction. For example, we may
need to shorten the denominator sum by a factor $r$ without
changing the numerators. It will suffice that $N/r\ge Z$.
Write $\widehat f(\xi)=
\int_{\R}f(t)e(-t\xi)\dd t$. Fix a nonnegative Schwartz
function $\phi$ which majorizes one on $[-1,1]$ and has
smooth compactly supported Fourier transform. One can
take a suitably rescaled squared modulus of the Fourier
transform of a smooth compactly supported function of integral one.
Use the measure
\begin{equation}\label{eq:measure}
  \int G\,d\mu_{Q,T}=\frac1T\int_{\R}\phi(t/T)
     \sum_{q\sim Q}\frac1q\sum_{\substack{x\bmod q\\x\ne0}}
                G(q,x,t)\dd t .
\end{equation}
We use $d\mu_W$ for the measure with $\sum_{q\sim Q}$
replaced by $\sum_{q\ge1} W(q/Q)$, where
$W\in C^\infty_c((0,\infty))$ is nonnegative and equal to one
on $[1,2]$. Both measures have mass $O(Q)$. Their dependence
on $Q,T$ will be understood when we use norms.

For positive integers $r$ define
\begin{align}
 A_n(q,x,t)&=\ind_{(n,q)=1}\sum_{(h,n)=1}a_{n,h}
       e_q(xh\ov n)e\left(\frac{tNh}{Hn}\right),\label{eq:An}\\
 F_r(q,x,t)&=\sum_{\substack{n\sim N\\r\mid n}} A_n(q,x,t),
                       \qquad F=F_1 .\label{eq:Fr}
\end{align}
An inverse with a coprimality restriction is used only
when that restriction holds. The restriction $(h,n)=1$ is applied after the variation
bound on the row. Its presence will be important for
the shorter intervals.

\begin{prop}\label{prop:real}
For all parameters in \eqref{eq:domain} and all integers
$k\ge1$,
\begin{equation}\label{eq:hybrid}
   \int |F|^{2k}\,d\mu_{Q,T}\ll_{\eps,k,\phi}
                  Y^\eps \cB_k(Q,T),
   \qquad
   \cB_k(Q,T)=(ZN)^k\left(Q+N^k+\frac{H N^{2k}}{ZQT}\right).
\end{equation}
The same bound holds for $d\mu_W$, with dependence also on $W$.
\end{prop}

We set $\cB_0(Q,T)=Q$ and often suppress the arguments.
In particular $ZN\cB_{k-1}\le\cB_k$. The term $N^k$
inside the parentheses can be absorbed at $T=1$.
At the shorter complementary modulus we need an estimate
for large $T$ as well.

\subsect{How the induction is arranged}
Put $s=2k$ and
\begin{equation}\label{eq:U}
                       U=\frac{H N^{s-1}}Q .
\end{equation}
Assume the proposition for $k-1$ with all admissible
parameters and weights. At $k=1$ the only input at order
zero is the bound for the mass. We prove the assertion with
the fixed smooth weight $W$, which implies the assertion
with the sharp range of moduli.

In the expansion of the smoothed moment the terms with
pairwise coprime denominators lead to a new modulus
$|d|\ll U/T$. In a block $|d|\sim D$ the length of the
new integration in the real frequency will be comparable
to $U/D$. Thus the last term in the parentheses at order
$k-1$ is comparable to $HN^{2k-2}/(ZU)$ throughout the blocks.
This is the use of the product $QT$ in the denominator
in \eqref{eq:hybrid}. The other terms of the expansion
will be estimated in norms for the original measure $d\mu_W$.
Only the complete moment must be nonnegative.

We write $A\ls B$ if $|A|\ll_\eps Y^\eps B$ for every $\eps>0$.
Constants can depend on fixed cutoffs, $k$, and fixed
powers used to specify ranges of parameters. When applying
the hypothesis at a smaller order with parameters bounded
by a fixed power of $Y$, we may choose a smaller $\eps$ there.
In Section~\ref{sec:shared}, the cost of using a norm at the
\emph{same} order will instead be kept explicit.

\par\Needspace{6.5\baselineskip}
\section{Two bounds from geometric sums}
\label{sec:pointwise}

The first estimate is uniform in the nonzero residue.
The second concerns real sums of fractions, with no modulus.
In both proofs the distance to the nearest integer leads
to an interval for a product of two integers. We count its
possible nonzero values first. We write $\|\alpha\|_{\R/\Z}$
for the distance from $\alpha$ to the nearest integer.
If $\varr(b)\le1$ and the support of $b$ lies in an interval
of length $L\ge1$, partial summation gives
\begin{equation}\label{eq:geom}
             \left|\sum_l b_l e(l\alpha)\right|
                    \ll \min\left(L,\|\alpha\|_{\R/\Z}^{-1}\right)
\end{equation}
by the geometric sum formula, with the trivial bound used at
integral $\alpha$. Passing to a subsequence $b_{fl}$ for
$f\ge1$ cannot increase $\varr$.

\begin{lem}\label{lem:point}
Let $q\ge1$ and $t\in\R$ satisfy $q,|t|\le Y^A$ for a fixed
$A\ge1$. If $x\ne0\bmod q$, then for every positive integer $r$,
\begin{equation}\label{eq:pt}
              \sum_{\substack{n\sim N\\r\mid n}}|A_n(q,x,t)|
                         \ls Z+\frac Nr .
\end{equation}
For each fixed $a\ge0$ we also have
\begin{equation}\label{eq:bigtwo}
   \sum_{r\le2N}\tau(r)^a|F_r|\ls N,\qquad
   \sum_{N/Z<r\le2N}\tau(r)^a |F_r|^2\ls ZN ,
\end{equation}
where $\tau$ is the divisor function.
\end{lem}

\begin{proof}
Assume $r\le2N$ and $(r,q)=1$. Open $(h,n)=1$ by
M\"obius inversion inside $A_n$. For $f\mid n$ with $f>Z$
there is at most one multiple of $f$ in the interval of
numerators. Such $f$ cost in total at most
$\sum_{n\sim N,\ r\mid n}\tau(n)\ls N/r$.

For $f\le Z$ write $h=f l$, $n=f m$, so that
$u=r/(r,f)$ divides $m$. As $(fm,q)=1$, the phase in $l$
has frequency
\[
                        \alpha=\frac{x\ov m}{q}+\frac{tN}{Hm}.
\]
The support in $l$ lies in an interval of length $Z/f$.
Choose an integer $z\equiv x\ov m\bmod q$ so that
\begin{equation}\label{eq:nearest}
             \|\alpha\|_{\R/\Z}
              =\frac{|m z+tNq/H|}{qm}.
\end{equation}
The product $m z$ is nonzero and belongs to a single
class modulo $qu$ since $u\mid m$ and $(q,u)=1$.
For any $j\ge0$ the condition
\[
                     |m z+tNq/H|\le 2^j qN/Z
\]
allows $O(1+2^j N/(Zu))$ choices for that product. Each
has $\ls 1$ representations in the ranges needed, since
we stop as soon as $2^j\ge 2Z/f$ by \eqref{eq:nearest},
and the products have polynomial size in $Y$.
By \eqref{eq:geom} the central range $j=0$ costs $O(Z/f)$
per pair and the successive differences of ranges cost
$O(2^{-j} Z/f)$ per pair, since $m\le2N/f$.
Summing gives a total for $f\le Z$ bounded by
\[
         \ls \sum_{f\le Z}\frac{Z}{f}
                 \left(1+\frac N Z\frac{(r,f)}r\right)
         \ls Z+\frac Nr ,
\]
using $\sum_{f\le Z}(r,f)/f\le \tau(r)(1+\log Z)$.
This proves \eqref{eq:pt}.

For the first part of \eqref{eq:bigtwo}, sum over divisors
of $n$ and use \eqref{eq:pt} at $r=1$. For the second,
use also $|F_r|\ls Z$ when $r>N/Z$.
\end{proof}

For the next estimate write
\[
 y=\sum_{i=1}^{s}\frac{Nh_i}{Hn_i},\qquad
 P=\prod_{i=1}^{s}n_i,\qquad \Delta=\sum_{i=1}^s h_i P/n_i.
\]
We have
\begin{equation}\label{eq:deltay}
                 \frac{\Delta}Q=U\frac{P}{N^s}y .
\end{equation}
Here $P$ is the product even when some denominators
share a prime.

\begin{lem}\label{lem:near}
Let $1\le L\le Y^A$ for fixed $A$. For each $i,n$ choose
an interval $I_{i,n}\subset[-H,H]$ of length at most $Z$.
The number of lists of integers $n_i\sim N$,
$h_i\in I_{i,n_i}$ with $|y|\le 1/L$ is
\begin{equation}\label{eq:near}
                       \ls (ZN)^s H/(ZL)+N^s .
\end{equation}
\end{lem}

\begin{proof}
Choose $\chi$ smooth and compactly supported with
$\widehat\chi\ge0$ and $\widehat\chi\ge1$ on $[-1,1]$,
using a rescaled autocorrelation. Majorizing the restriction
on $y$ by $\widehat\chi(-Ly)$, we bound the count by
\[
 \frac1L\int_\R|\chi(t/L)|
    \prod_{i=1}^s\left(\sum_{n\sim N}
     \left|\sum_{h\in I_{i,n}} e\left(\frac{tN h}{H n}\right)
                            \right|\right)\dd t .
\]
For each $n$ let $j$ be the nearest integer to $tN/(Hn)$,
breaking ties arbitrarily. When $j=0$, the inner sum is
$O(Z/(1+Z|t|/H))$ by the geometric sum formula. When
$j\ne0$, count products $nj$ in $|nj-tN/H|\le2^lN/Z$
for $l\ge0$. There are $O(2^l N/Z)$ such integers, each
with $\ls 1$ representations for $t$ in the support of the
integral and $2^l\le4Z$. These scales suffice as
$|nj-tN/H|\le N$. With the weight $O(2^{-l} Z)$ in the
successive ranges, we obtain
\[
       \sum_{n\sim N}\left|\sum_{h\in I_{i,n}}
                    e\left(\frac{tN h}{H n}\right)\right|
              \ls \frac{ZN}{1+Z|t|/H}+N .
\]
Taking the $s$-th power and integrating with $s\ge2$ gives
\eqref{eq:near}.
\end{proof}

Sums in the next display range over all lists of
Lemma~\ref{lem:near}, without the restriction on $y$.
For fixed $c>0$ we get
\begin{align}
  \sum_{\bn,\bh}\min(1,Q/|\Delta|)
            &\ls \frac{(ZN)^s H}{ZU}+N^s\ll \cB_k,\label{eq:errd}\\
  \frac1Q\sum_{\bn,\bh}\ind_{|y|\le c/T}
            &\ls \frac{(ZN)^s H}{ZQT}+\frac{N^s}Q\ll\cB_k .
                                                   \label{eq:errq}
\end{align}
In \eqref{eq:errd} take the minimum to be one at $\Delta=0$.
If $U\ge1$, use \eqref{eq:deltay} and start with $|y|\le1/U$,
then double the radius up to the fixed bound on $|y|$.
For $U<1$ the count of all lists suffices. To check the
last inequalities, note that $(ZN)^s H/(ZU)=QZ^{2k-1}N\le
Q(ZN)^k$, that $(ZN)^k\le N^{2k}$ and that $Z\ge 1$.

\par\Needspace{6.5\baselineskip}
\section{The complementary modulus}
\label{sec:switch}

Expand $\int |F|^{2k}\,d\mu_W$ and denote by $\cP_k$
the sum over lists with $(n_i,n_j)=1$ for every $i\ne j$.
We keep the same weight $W$ when we treat the other lists
in Section~\ref{sec:shared}.

\begin{prop}\label{prop:coprime}
Under the induction hypothesis of Section~\ref{sec:real},
we have $|\cP_k|\ls\cB_k$.
\end{prop}

\subsect{Interchanging the divisor and its complement}
Assume $N>2$, since bounded $N$ is immediate. Change the
signs of the last $k$ numerators. Each tuple of reduced fractions with
pairwise coprime denominators now has weight
\[
          \prod_{i=1}^{s} a^{(i)}_{n_i,h_i},\qquad
          a^{(i)}_{n,h}=
          \begin{cases}
           a_{n,h} & i\le k,\\
           \ov{a_{n,-h}} & i>k .
          \end{cases}
\]
The support intervals on the last $k$ rows are reflected.
The remaining factor from integration and
orthogonality is
\begin{equation}\label{eq:firstzero}
 \widehat\phi(-Ty)\sum_{q\ge1} W(q/Q)
       \left(\ind_{q\mid\Delta}
              -\frac{\ind_{(q,P)=1}}q\right).
\end{equation}
Indeed, for each prime dividing $P$ exactly one summand in
$\Delta$ is nonzero modulo that prime. Thus $(P,\Delta)=1$
and $\Delta\ne0$. All divisors of $\Delta$ are already
coprime to $P$. The second term in \eqref{eq:firstzero}
is the contribution removed by omitting $x=0$.

For $B>0$ we have
\begin{equation}\label{eq:harm}
   \sum_{\substack{m\ge1\\(m,P)=1}}\frac1m W(B/m)
       =\frac{\ph(P)}P \int_0^\infty W(u)\frac{du}{u}
             +O\big(\tau(P)\min(1,1/B)\big).
\end{equation}
The same formula holds with $W(m/B)$. For $B\ge1$, open
the coprimality by M\"obius inversion. The error on the
multiples of each divisor of $P$ is at most the total variation
of the function being summed, which is $O(1/B)$. For $B<1$
both sides are bounded.

In the first term of \eqref{eq:firstzero} use the signed
divisor $d=\Delta/q$. In the second term we apply
\eqref{eq:harm} first with $B=Q$ and then with
$B=|\Delta|/Q$ to replace the sum over $q$ by
\[
           \sum_{\substack{d\ne0\\(d,P)=1}}
                        \frac1{|d|} W\left(\frac{\Delta}{dQ}\right).
\]
The support of $W$ imposes the sign of $d$. The summed cost
of the two errors, with $\widehat\phi(-Ty)$ present, is
$\ls\cB_k$ by \eqref{eq:errq} and \eqref{eq:errd} respectively.
In particular, the range $|\Delta|<Q$ causes no singularity.

The pair of terms in \eqref{eq:firstzero} has become, up to
these errors,
\begin{equation}\label{eq:secondzero}
 \widehat\phi(-Ty)\!
 \sum_{\substack{d\ne0\\(d,P)=1}}
    W\left(\frac{U}{d}\frac{P}{N^s}y\right)
    \frac1{|d|}\!
    \sum_{\substack{v\bmod |d|\\v\ne0}}
                   e_{|d|}\left(v\sum_i h_i\ov n_i\right).
\end{equation}
To see this, use orthogonality for $d\mid\Delta$, and multiply
the residue by $P$, a unit modulo $|d|$. The subtracted
$1/|d|$ removes exactly $v=0$. We can therefore use
Lemma~\ref{lem:point} even when the new modulus is composite.

\subsect{The length of the real integral}
The supports in \eqref{eq:secondzero} give $|d|\ll U/T$.
Split the sum by sign and into blocks $D<|d|\le2D$ with
$D\ge1/2$. For a nonempty block put
\[
                     S=\max(1,U/D).
\]
Thus $DS\as U$ and $T\ll S$. The two weights in
\eqref{eq:secondzero} together have the representation
\begin{equation}\label{eq:ftswitch}
  \frac1S\int_{\R^2} a_d(t/S,w)\,
      e(ty)e\big(w\log(P/N^s)\big)\dd t\dd w ,
 \qquad |a_d(u,w)|\ll_A (1+|u|+|w|)^{-A}.
\end{equation}
In fact, in the coordinates $z=Sy$ and $l=\log(P/N^s)$
the weight is
\[
         \widehat\phi(-Tz/S)\,W\big(U\exp(l)z/(dS)\big).
\]
Insert a fixed smooth cutoff in $l$ equal to one on
$[0,s\log 2]$. Both variables are now in a fixed compact set
and all derivatives are bounded uniformly. Fourier inversion
in these two variables proves \eqref{eq:ftswitch}. We used
the same $S$ throughout the block, so $t$ in $e(ty)$ can
be held fixed as $d$ varies.

\subsect{Removing the pairwise restrictions}
We need to sum a product of $s$ separate expressions.
For each pair $i<j$, take independent random signs
$\epsilon_{ij,f}$ of mean zero, $1\le f\le2N$, with independent
families at distinct pairs. Then
\begin{equation}\label{eq:signpair}
 \ind_{(n_i,n_j)=1}
   =\E\left[
       \left(\sum_{f\mid n_i}\mu(f)\epsilon_{ij,f}\right)
       \left(\sum_{g\mid n_j}\epsilon_{ij,g}\right)\right].
\end{equation}
Multiplying and taking expectations treats every pair.
For each realization, the new multiplier on the row with
denominator $n_i$ is a scalar of absolute value at most
$\tau(n_i)^{s-1}$. These scalars are the same for every
$d,v,t$. The phase involving
$w$ contributes a further factor $e(w\log(n_i/N))$ and
$(d,P)=1$ becomes the separate restrictions $(d,n_i)=1$.

After this step all lists may occur in the separated sums.
We used $\Delta\ne0$ and $(\Delta,P)=1$ only before the
removal of the pairwise restrictions. Formula
\eqref{eq:signpair} is applied to \eqref{eq:secondzero},
which is defined for all lists. There is no new change of
divisor for the added lists.

\subsect{Applying the preceding moment}
For fixed signs and $w$ we have sums $F^{(i)}(|d|,v,t)$ of
the form \eqref{eq:Fr} with $r=1$ and the weights just
described. Normalize the rows to have variation at most
one, at total cost $\ls 1$. By
\eqref{eq:ftswitch} it suffices to bound, uniformly in the
signs and $w$,
\begin{equation}\label{eq:product}
 \frac1S\int_\R (1+|t|/S)^{-A}
     \sum_{|d|\sim D}\frac1{|d|}
          \sum_{\substack{v\bmod |d|\\v\ne0}}
                \prod_{i=1}^{2k}|F^{(i)}(|d|,v,t)|\dd t
\end{equation}
for a large fixed $A$. Here $d$ has one fixed sign.
We have used a further factor $(1+|w|)^{-2}$ to integrate
in $w$. We may restrict $|t|$ to a fixed power of $Y$,
since $D,S$ are bounded by fixed powers of $Y$. The
discarded tail is negligible by the trivial estimate for
the sums on taking $A$ sufficiently large.

Apply \eqref{eq:pt} to two of the factors, at cost $\ls N^2$.
If $k=1$, the remaining measure has mass $O(D)$. If $k\ge2$,
apply H\"older with exponent $2k-2$ to the remaining factors
for the measure in \eqref{eq:product}. Each integral of a
$(2k-2)$-nd power is
\begin{equation}\label{eq:lowerapp}
 \ls (ZN)^{k-1}
         \left(D+N^{k-1}+\frac{H N^{2k-2}}{Z DS}\right).
\end{equation}
For $|t|\le S$ this follows from the induction hypothesis
at $Q'=D$, $T'=S$. On the successive ranges
$2^{l-1} S<|t|\le2^lS$, take $T'=2^l S$.
The factor $2^l$ from the normalization is absorbed by
the decay of the weight, and the last term only decreases.

On multiplying by $N^2$, the three terms of
\eqref{eq:lowerapp}, divided by $(ZN)^k$, are bounded by
constant multiples of
\begin{equation}\label{eq:three}
 \frac NZ D\ll\frac{H N^{2k}}{ZQT},\qquad
 \frac{N^k}Z,\qquad
 \frac{H N^{2k-1}}{Z^2 DS}\ll\frac Q{Z^2},
\end{equation}
using $D\ll U/T$ and $DS\as U$. At $k=1$ the first
calculation suffices. Since $Z\ge 1$, summing over the
$O(1+\log Y)$ blocks proves Proposition~\ref{prop:coprime}.
\hfill$\square$

\par\Needspace{6.5\baselineskip}
\section{Denominators with a common prime}
\label{sec:shared}

It remains to estimate the difference between the complete
moment and $\cP_k$. This difference is a sum with complex
coefficients. The union of the conditions $p\mid(n_i,n_j)$
must be accounted for before taking absolute values of
the individual sums. We first remove small primes from the
denominators. This will give a small constant in the only
estimate where a norm of order $2k$ occurs to its full power.

\subsect{A norm at the same order}
Use norms for $d\mu_W$ throughout this section, put $s=2k$,
and fix an arbitrarily small $\eta>0$. For now restrict the
coefficients to $n$ with all prime factors greater than $p_0$,
where $p_0$ will depend only on $k,\eta$. For $Y_0\ge2$ let
$K=K(Y_0)\ge1$ be the least constant such that
\begin{equation}\label{eq:K}
               \|F\|_s\le K(YN)^\eta\cB_k^{1/s}
\end{equation}
for all such rows and all parameters in
\eqref{eq:domain} with $Y\le Y_0$. The fixed weights are $W,\phi$. This is finite by the trivial estimate. We
will obtain a bound for $K$ independent of $Y_0$.
Write $R=N/Z\ge1$ and
\[
           b(r)=r^{-1/2-\eta}\tau(r).
\]

\begin{lem}\label{lem:shrink}
For $r\le R$,
\begin{equation}\label{eq:shrunk}
          \|F_r\|_s\le K(YN)^\eta\cB_k^{1/s} b(r).
\end{equation}
\end{lem}

\begin{proof}
The claim is immediate if $r$ has a prime factor at most
$p_0$. Otherwise write $n=r m$. In addition to $(h,m)=1$,
use M\"obius inversion for $(h,r)=1$ and put $h=f l$ with
$f\mid r$. For each $f$ we impose $(m,f)=1$ on the row
for $m$ and retain $(l,m)=1$ in the numerator sum. The
new parameters and residue are
\[
             N'=N/r,\quad H'=H/f,\quad Z'=\max(1,Z/f),\quad x'=xf\ov r\bmod q .
\]
Indeed $tNh/(Hn)=tN'l/(H'm)$. If $(r,q)=1$, the change
of residue permutes the nonzero residues, with no change in
the measure. If $(r,q)>1$, the original sum vanishes. We
can thus use the norm extended to all moduli for the new
weights $a_{rm,fl}\ind_{(m,f)=1}$ on $(m,l)$.
Passing to this subsequence does not increase the row variation.

A nonempty sum has $f\le H$. Since $r\le R$ we have
$1\le Z'\le\min(H',N')$. Also $H'/Z'\le H/Z$, $Y'\le Y$
and $\cB'_k\le r^{-k}\cB_k$. Hence \eqref{eq:K} applies
with the same $Y_0$ and gives a factor $r^{-1/2-\eta}$
relative to its right side for each $f$.
The triangle inequality gives \eqref{eq:shrunk}.
\end{proof}

\subsect{An exact expansion over pairs}
For every unordered pair $\{i,j\}$ take a positive integer
$d_{ij}=d_{ji}$, with no $d_{ii}$. We have
\begin{equation}\label{eq:pairmob}
 1-\prod_{i<j}\ind_{(n_i,n_j)=1}
   = -\sum_{\substack{d_{ij}\mid(n_i,n_j)\ (i<j)\\
                          \text{some }d_{ij}>1}}
                        \prod_{i<j}\mu(d_{ij}).
\end{equation}
For fixed squarefree $d_{ij}$ put $r_i=\lcm_{j\ne i}d_{ij}$.
The divisibilities on $n_i$ reduce to $r_i\mid n_i$. Each
term of the difference from $\cP_k$ is now an integral of
a product of the $F_{r_i}$ and their conjugates. We may
bound its absolute value by the integral of
$\prod_i|F_{r_i}|$.

For the lists with every $r_i\le R$, H\"older's inequality
and Lemma~\ref{lem:shrink} give in total at most
\begin{equation}\label{eq:small}
        K^s(YN)^{s\eta}\cB_k
                   \sum_{\bd\ne\mathbf 1}\prod_i b(r_i),
\end{equation}
with the sum restricted to squarefree entries having no
prime factor at most $p_0$. There is no implicit loss
in this estimate. For each prime $p>p_0$ we choose the
pairs for which $p\mid d_{ij}$. A nonempty choice forces
$p$ into at least two of the $r_i$. Thus on dropping
the upper bounds on $r_i$, the sum in \eqref{eq:small}
is at most
\begin{equation}\label{eq:absorb}
          \prod_{p>p_0}\left(1+C_s p^{-1-2\eta}\right)-1.
\end{equation}
Choose $p_0$ so that this is at most $1/4$. The extra
$r^{-\eta}$ in Lemma~\ref{lem:shrink} is the reason for
retaining the factor $N^\eta$ in \eqref{eq:K}.

\subsect{At least one large least common multiple}
Put
\[
  L=\left(\sum_{r\le2N}\tau(r)^{s-1}|F_r|^2\right)^{1/2},
  \qquad
  L_>=\left(\sum_{R<r\le2N}\tau(r)^{s-1}|F_r|^2\right)^{1/2}.
\]
Here $L$ denotes a function on the space of $q,x,t$.
The part of \eqref{eq:pairmob} with at least one $r_i>R$
costs at most
\begin{equation}\label{eq:large}
                           s\int L_> L^{s-1}\,d\mu_W .
\end{equation}
To verify this, choose one index with $r_i>R$, and work at
fixed $q,x,t$. Sum each $d_{ij}$ over the same finite
set of squarefree integers up to $2N$, extending every
factor by zero when its least common multiple exceeds $2N$.
Each variable $d_{ij}$ occurs in two
nonnegative factors after we take the absolute values
of the $F_{r_i}$. Sum over that variable by Cauchy--Schwarz,
replacing each of the two factors by its norm in that
variable. Repeating for every pair bounds the sum by the
product of the norms in all variables incident to each
index. The number of
lists incident to a single index with least common multiple
$r$ is at most $\tau(r)^{s-1}$. This gives one copy of
$L_>$ and $s-1$ copies of $L$, as claimed.

By \eqref{eq:bigtwo},
\begin{equation}\label{eq:Llarge}
                 L_>\ls (ZN)^{1/2}\qquad(|t|\le Y^A)
\end{equation}
for any fixed $A>1$. Outside this range we may use the
trivial bounds for $L,L_>$ and the rapid decay of $\phi$.
The resulting integrals of their products of bounded degree
are smaller than any fixed negative power of $Y$.
We claim that
\begin{align}
                  \|L\|_s&\ll_{\eta,s} K(YN)^\eta\cB_k^{1/s},
                                             \label{eq:Lhigh}\\
             \|L\|_{s-2}&\ls \cB_{k-1}^{1/(s-2)}
                                  \quad(k\ge2). \label{eq:Llow}
\end{align}
Here the constants also have the fixed weight dependences
of Section~\ref{sec:real}. For the first bound, the triangle
inequality in $L^{s/2}$ and \eqref{eq:shrunk} give
\[
  \left\|\sum_{r\le R}\tau(r)^{s-1}|F_r|^2\right\|_{s/2}
        \le K^2(YN)^{2\eta}\cB_k^{2/s}
                          \sum_{r\ge1}\tau(r)^{s-1}b(r)^2 .
\]
The series converges. The large $r$ terms satisfy the same
bound up to a constant by \eqref{eq:Llarge} with a small
enough loss, since $\cB_k\ge Q(ZN)^k$.

For \eqref{eq:Llow}, perform the same change of variables
as in Lemma~\ref{lem:shrink} and apply the induction
hypothesis for $k-1$. This gives for $r\le R$
\[
       \|F_r\|_{s-2}\ls r^{-1/2}\tau(r)\cB_{k-1}^{1/(s-2)}.
\]
We can sum the squares with the prescribed weights since
$\sum_{r\le2N}\tau(r)^{s+1}/r\ls1$. The larger $r$ are
again covered by \eqref{eq:Llarge}.

Finally, use \eqref{eq:Llarge} once in \eqref{eq:large}
and apply Cauchy--Schwarz to $L^{s-1}=L^k L^{k-1}$. This
bounds \eqref{eq:large} by
\begin{align}
     &\ls (ZN)^{1/2}
         K^k(YN)^{k\eta}\cB_k^{1/2}\cB_{k-1}^{1/2}
       \ll K^k(YN)^{k\eta}\cB_k . \label{eq:halfpow}
\end{align}
For $k=1$ the second factor in Cauchy--Schwarz is the square
root of the mass, so the formula still applies. The crucial
power of $K$ here is $k$.

\subsect{Closing the estimate}
Proposition~\ref{prop:coprime}, \eqref{eq:small}--\eqref{eq:absorb}
and \eqref{eq:halfpow} bound the entire moment. Take the
total losses hidden by $\ls$ in the first and third bounds
to be at most $Y^{k\eta/2}$ up to constants. Divide by
$(YN)^{s\eta}\cB_k$ and take the supremum defining $K$.
We obtain
\[
                K^{2k}\le C_1+\tfrac14 K^{2k}+C_2 K^k ,
\]
where the $C_i$ are independent of $Y_0$. This proves
\eqref{eq:K} with a bounded $K$.

To restore the other coefficients, write $n=r m$ with all
prime divisors of $r$ at most $p_0$ and all prime divisors
of $m$ greater than $p_0$. For fixed $r\le R$ the proof of
Lemma~\ref{lem:shrink} applies to this part, since the
row on $m$ now has the required support.
The sum of $b(r)$ over such $r$ converges by a finite
Euler product. For $r>R$, \eqref{eq:pt} gives $\ls Z$
pointwise on $|t|\le Y^A$ even with the support condition
on $m$. There are at most
$O_{p_0}((1+\log(2N))^{\pi(p_0)})$ such $r$ for $N\ge1$.
As $Z\le(ZN)^{1/2}$, these terms are admissible in norm
by the triangle inequality. Bounded $N$ can also be treated
directly.

Since $N\le Y$ and $\eta>0$ was arbitrary, we have obtained
\eqref{eq:hybrid} for all the coefficients at order $k$.
This completes the proof of Proposition~\ref{prop:real}.
\hfill$\square$

\par\Needspace{6.5\baselineskip}
\section{Taking both maxima before averaging}
\label{sec:return}

We deduce Theorem~\ref{th:moment} from
Proposition~\ref{prop:real}. The order in which the
restrictions are removed matters.

\subsect{Why we keep reduced fractions for short intervals}
Take $H=2N$, $Z=T=1$ and $Q=N^k$ with $k\ge2$.
Put mass $1/3$ at $h=n$ on each row. Without the condition
$(h,n)=1$ all phases on a given sum would be identical,
including the real character. Even just the primes $q\sim Q$
would give a lower bound $\gg Q N^{2k}/\log Q$ in
\eqref{eq:hybrid}. Here $\cB_k=2(1+N)QN^k$, which is too
small by a power of $N$. Taking $T=2N$ instead would leave
the lower bound unchanged and give $\cB_k=3QN^k$.
We shall first pass to full lengths with both maxima for
reduced fractions.

\subsect{A single real frequency}
For each $q,x$ the frequencies $Nh/(Hn)$ lie in
$[-1,1]$. Choose a Schwartz function $\psi$ with
$\widehat\psi=1$ there. Then
\[
  F(q,x,0)=\int_\R\psi(t)F(q,x,t)\dd t,\qquad
  |F(q,x,0)|^{2k}\ll_{\psi,k}
          \int_\R|\psi(t)|\,|F(q,x,t)|^{2k}\dd t.
\]
Use Proposition~\ref{prop:real} with $T=1$ for $|t|\le1$
and with $T=2^j$ for $2^{j-1}<|t|\le2^j$, $j\ge1$.
The factor $T$ in removing the normalization and the small
power of $2+Q+H+N+T$ are absorbed by the decay of $\psi$.
Since $\cB_k(Q,T)\le\cB_k(Q,1)$, the moment at $t=0$ is
bounded by
\begin{equation}\label{eq:shortmom}
       \ll_\eps (2+N+H+Q)^\eps (ZN)^k
                \left(Q+N^k+\frac{H N^{2k}}{ZQ}\right).
\end{equation}

\subsect{Denominator intervals}
Arrange the integers in the range of $n$ in a binary tree
of intervals, padding by zeros to a power of two. At any
level write $F_B$ for the sum restricted to a block $B$
of that level. For independent signs $\epsilon_B$ of mean
zero, convexity gives
\[
 \sum_B |F_B|^{2k}
 \le \left(\sum_B |F_B|^2\right)^k
 \le \E\left|\sum_B\epsilon_B F_B\right|^{2k}.
\]
Each realization uses common rows for all moduli and
preserves the variation bound. Summing over $q,x$ gives
\eqref{eq:shortmom} for the sum of the moments over the
blocks at this level. An interval is a union of at most
two blocks per level. Applying H\"older and summing over levels
costs $O_k((1+\log(2N))^{2k})$ in the moment, which we can
absorb in the arbitrary small power. We have therefore
obtained \eqref{eq:shortmom} with the maximum over $J$ inside.

\subsect{Numerator intervals}
Now assume $1\le H\le N\le Q$. Use a separate binary tree
for each sign of $h$. At one level there are $O(H/Z)$
blocks of length at most $Z$, with $1\le Z\le H$, taking
$Z=1$ for singletons. Truncating a row to one such block
multiplies its variation norm by at most three. Apply
\eqref{eq:shortmom} with the maximum over $J$ to each block.
The sum of these bounds at the given level, divided by
$(HN)^k$, is
\begin{equation}\label{eq:sumnum}
       \ll_\eps Q^\eps
         \left(\left(\frac ZH\right)^{k-1}(Q+N^k)
             +\left(\frac ZH\right)^{k-2}\frac{N^{2k}}Q\right).
\end{equation}
For $k\ge2$ both exponents are nonnegative. H\"older on
the blocks of an interval, followed by summation over
the levels, gives the required bound for both maxima,
using $2N^k\le Q+N^{2k}/Q$. When $k=1$ and $I=\R$
we split the support into $h>0$ and $h<0$, apply the
denominator maximum with $Z=H$ on each part and add in norm.

\subsect{Unreduced fractions at full length}
Finally separate the terms of $S_{q,I,J}(x)$ according
to $g=(h,n)$. In each part put $h=g l$ and $n=g m$,
keeping $(g,q)=1$. The phase becomes $e_q(xl\ov m)$.
The new rows $a_{gm,gl}$ have variation norm at most one,
and the two intervals become $I/g$ and $J/g$. Apply the
bound just proved with heights $H/g$ and $N/g$ and
with reduced fractions. We can drop $(g,q)=1$ in the
upper bound for the norm. Relative to the full right
side of \eqref{eq:moment} the cost in norm is at most
$1/g$ apart from the same implied constant, since
$(N/g)^{2k}\le N^{2k}$. The triangle inequality and
summation over $g\le H$ finish the proof of
Theorem~\ref{th:moment}. \hfill$\square$

\par\Needspace{6.5\baselineskip}
\section{A bilinear remainder in an arithmetic progression}
\label{sec:progressions}

For a positive integer $d$, a reduced class $a\bmod q$
and $0\le y\le X$, let
\begin{equation}\label{eq:R}
  R_q(d;a,y)=\ind_{(d,q)=1}
       \left(\sum_{\substack{1\le l\le y/d\\dl\equiv a\bmod q}}1
                              -\frac{y}{qd}\right).
\end{equation}
The free variable $l$ will produce the smooth numerator
in Theorem~\ref{th:moment}.

\begin{thm}\label{th:bilin}
Fix an integer $k\ge2$ and $\sigma>0$. Suppose
\begin{equation}\label{eq:MN}
   Q\ge X^{1/2},\qquad 1\le M\le
    \left(\frac{X^k}{Q^{k+1}}\right)^{1/(k-1)}X^{-\sigma},
             \qquad 1\le N\le Q^{1/k}.
\end{equation}
For every common sequence of complex coefficients
$|\beta_n|\le 1$ there is a bound
\begin{equation}\label{eq:bilin}
 \sum_{q\sim Q}\Mstar_{a\bmod q}
     \sum_{m\le M}
       \sup_{\substack{0\le y\le X\\ J\subset[1,N]}}
       \left|\sum_{n\in J}\beta_n R_q(mn;a,y)\right|
                    \ll_{k,\sigma} X^{1-c},
\end{equation}
where $J$ ranges over intervals. One may take $c=\sigma/200$.
\end{thm}

Thus the coefficient on $m$ may vary with $q$ and $a$.
The endpoints of $J$ and $y$ may also vary with $m$.
Multiplying either coefficient sequence by factors of size
$X^{o(1)}$, with the factors on $n$ common to the moduli and
the other variables, is allowed after decreasing $c$.
One can also subtract the exact average of the count over
the reduced classes in \eqref{eq:R}. By inclusion-exclusion
the cost of this change is $O(\tau(q)/\ph(q))$ per pair,
giving $\ll MN X^{o(1)}$ in total. This is acceptable since
$M\le X^{1-\sigma}/Q$ and $N\le Q^{1/2}$.

\subsect{Poisson summation in the multiple}
We first replace the interval in \eqref{eq:R} by a smooth
weight. Put $\eta=\sigma/100$. For each $q,m$ we allow a function $P$ supported
in $[-1,2]$, with $\|P^{(j)}\|_\infty\ll_j X^{j\eta}$ for
all $j\ge0$, uniformly in those indices. We may choose $P$
after fixing $a$ for each $q$. The function is the same for
all $n$ at the given $q,m$. All constants in this smooth
case may depend on the constants in the derivative bounds.
For $(mn,q)=1$ replace $R_q(mn;a,y)$ by
\begin{align}
  &\sum_{\substack{l\in\Z\\mnl\equiv a\bmod q}}
           P\left(\frac{mnl}X\right)-\frac{X}{qmn}\widehat P(0)
   \nonumber\\
  &\hspace{16mm}=\frac{X}{qmn}\sum_{h\ne0}
               \widehat P\left(\frac{hX}{qmn}\right)
                 e_q(a\ov m h\ov n),\label{eq:poismultiple}
\end{align}
by Poisson summation. Set the expression to zero otherwise.

Work in blocks of lengths $M_1,N_1$ with
$M_1\le m\le 2M_1$, $N_1\le n\le2N_1$,
$1\le M_1\le M$, $1\le N_1\le N$, retaining the original
upper bounds. Use disjoint blocks and include the endpoints
as needed. The fixed block restriction on $n$ can be inserted
in the row of weights. Write
\[
                        H_0=M_1N_1 Q/X .
\]
By integration by parts the part with $|h|>10X^{2\eta}H_0$
is negligible, even after all sums. More precisely, for a
smooth dyadic partition of the positive and negative $h$,
we may discard the entire blocks past this threshold, with
cost $O_B(X^{-B})$ for each fixed $B$. Each remaining block
has a fixed smooth cutoff $V(h/H)$ away from zero, at
\begin{equation}\label{eq:Hrange}
           1\le H\ll X^{2\eta}H_0\le X^{2\eta-\sigma}N_1 .
\end{equation}
Indeed, $M Q/X\le X^{-\sigma}(X/Q^2)^{1/(k-1)}$.
A smooth cutoff at the first scale covers $|h|=1$.
If there is no remaining block the desired bound already holds
for these $M_1,N_1$. Otherwise $H\le N_1$ for large $X$.

\subsect{Keeping the coefficient on the denominator common}
On a block of fixed sign let
\[
           u=\log\frac{|h|N_1}{Hn},
       \qquad b=\frac{\operatorname{sgn}(h) H X}{qm N_1}.
\]
Thus $|b|\ll X^{2\eta}$ and the Fourier weight is
$\widehat P(b\exp(u))$. Multiply this function of $u$ by
a fixed smooth compactly supported cutoff which equals
one on the required range. It and its derivatives of order
$j$ are $O_j(X^{2j\eta})$ since $P$ is bounded with
bounded support. Fourier inversion gives
\begin{equation}\label{eq:logft}
   \widehat P\left(\frac{hX}{qmn}\right)
     =\int_{\R} c_{q,m}(t)
        (|h|/H)^{it}(n/N_1)^{-it}\dd t,
 \qquad |c_{q,m}(t)|\ll X^{4\eta}(1+|t|)^{-2}.
\end{equation}
All dependence on the choice of $P$ remains in $c_{q,m}$.
Integration by parts to a sufficiently high order permits
us to keep only $|t|\le X^{3\eta}$, at negligible total
cost. These integrations concern the auxiliary function
of $u$. Its bounds of high order follow from differentiating
$\widehat P$ using the moments of $P$.

For fixed $t$, the row of weights on this block can be
taken to be
\[
       a_{n,h}=\beta_n\frac{N_1}{n}(n/N_1)^{-it}
                   V(h/H)(|h|/H)^{it}
\]
for $h\ne0$, zero at $h=0$. The variation norm of each row
is $O(1+|t|)$ by integration of the absolute derivative of
$V(v)|v|^{it}$ away from zero. The height is at most a fixed
multiple of $H$, which is at most $N_1$ for large $X$ by the
power margin in \eqref{eq:Hrange}. All rows are common
to the moduli.

\subsect{The power saving}
The points $a\ov m$ used for a given $q$ are distinct
nonzero residues for $(m,q)=1$ since $m\le M\le Q$
and $(a,q)=1$.
Apply \eqref{eq:sample} with $M$ replaced by the bound
$2M_1$ truncated at $M$. The factor $N_1^{2k}/Q$ in
\eqref{eq:moment} is at most $Q$. For any fixed $\eps>0$,
using also \eqref{eq:logft}, our block contributes at most
\begin{equation}\label{eq:block}
 \ll X^{\eps+8\eta}
      \frac X{QM_1N_1}(QM_1)^{1-1/(2k)}
                        \left(Q^2(H_0N_1)^k\right)^{1/(2k)}
\end{equation}
to the smooth version of \eqref{eq:bilin}.
Here the integral bound from \eqref{eq:logft} costs
$O(X^{4\eta})$, normalization of the rows costs at most
$O(X^{3\eta})$, and replacing $H$ by $H_0$ in
\eqref{eq:Hrange} costs $O(X^\eta)$. The estimate is
uniform in the choice of the interval on $n$, since that
maximum was taken inside the moment.

After division by $X$, the $2k$-th power of the displayed
product apart from $X^{\eps+8\eta}$ is
\[
       \frac{M_1^{k-1}Q^{k+1}}{X^k}\le X^{-(k-1)\sigma}.
\]
Taking $\eps=\eta=\sigma/100$ gives
$2k(\eps+8\eta)<(k-1)\sigma/2$ for every $k\ge2$.
Since $(k-1)\sigma/(4k)\ge\sigma/8$, summing the
logarithmically many scales in each variable gives
$O_{k,\sigma}(X^{1-\eta})$ for the smooth estimate
with the fixed derivative bounds.

\subsect{The endpoints}
Convolve $\ind_{(0,y/X]}$ with a nonnegative smooth
kernel of mass one and radius $X^{-\eta}$. Its difference
from the indicator is bounded in absolute value by two
nonnegative smooth functions near $0$ and $y/X$, each of
integral $O(X^{-\eta})$ and satisfying the same derivative
bounds. Apply the smooth estimate to the convolution
and to both error terms, using $|\beta_n|$ for the latter.
The main terms of the two error estimates have total cost
\[
       \ll X^{1-\eta}
          \sum_{q\sim Q}\frac1q
          \sum_{m\le M}\frac1m\sum_{n\le N}\frac1n
       \ll X^{1-\eta}(1+\log X)^2 .
\]
This handles $y$ even when the two endpoint neighborhoods
overlap. The uniformity of the argument allows the choices
of $y,J$ separately for each $q,m$ after $a$ is chosen.
Since $X^{-\eta}(1+\log X)^2\ll_\sigma X^{-\sigma/200}$,
this proves Theorem~\ref{th:bilin}.
\hfill$\square$

\par\Needspace{6.5\baselineskip}
\section{The sieve and the choice of moment}
\label{sec:sieve}

We now prove Theorems~\ref{th:BT} and~\ref{th:rough}.
Fix $k$ as in \eqref{eq:k} and take a sufficiently small
$\sigma>0$. We will use the two bounds
\[
        M=X^{\mu_k-\sigma},\qquad N=X^{\nu_k-\sigma},\qquad
        D=MN=X^{\cD-2\sigma}.
\]
Both exponents in \eqref{eq:level} are positive, and
\eqref{eq:MN} holds. For an interval $I=(b,c]\subset[0,X]$
and a reduced class $a\bmod q$, let $\cA$ be the positive
integers of $I$ in that class. Use the reference mass
$A=|I|/q$ and the multiplicative function
\[
         g(d)=\frac{\ind_{(d,q)=1}}d .
\]
For \emph{every} positive integer $d$, the error in
counting the elements of $\cA$ divisible by $d$ is
\begin{equation}\label{eq:sieveR}
     r(\cA,d)=\#\{n\in\cA:d\mid n\}-g(d)A
                         =R_q(d;a,c)-R_q(d;a,b).
\end{equation}

\subsect{The precise form of the sieve}
For $w\ge2$ write $P(w)=\prod_{p<w}p$ and
$V_q(w)=\prod_{p<w}(1-g(p))$. With the notation
$\cS(\cA,w)=\#\{n\in\cA:(n,P(w))=1\}$, Iwaniec's
theorem~\cite[Theorem~1, (7)--(9)]{IwLS} gives, for
$w\le\sqrt D$ and $s_0=\log D/\log w$,
\begin{align}
  \cS(\cA,w)&\le A V_q(w)
       \{F_{\rm lin}(s_0)+O(\rho)+o_\rho(1)\}+\cR^+,
                                                      \label{eq:upper}\\
  \cS(\cA,w)&\ge A V_q(w)
       \{f_{\rm lin}(s_0)-O(\rho)-o_\rho(1)\}-\cR^- .
                                                      \label{eq:lower}
\end{align}
Here $0<\rho<1/3$ is fixed, $D$ tends to infinity and
each remainder is a sum of $O_\rho(1)$ expressions
\begin{equation}\label{eq:sievemodel}
        \sum_{\substack{m<M\\m\mid P(w)}}\alpha_m
        \sum_{\substack{n<N\\n\mid P(w)}}\beta_n\,r(\cA,mn),
             \qquad |\alpha_m|,|\beta_n|\le1.
\end{equation}
We use the form in (9) of that theorem with separate
divisibilities, so a common prime of $m,n$ is permitted.
The statement immediately after (9) gives coefficients
independent of the sequence at fixed sieve parameters.
This allows us to use one $\beta$ for all $q,a,I$.
Primes dividing $q$ have density zero. Equivalently, one
may omit them from the sieving set, since all the terms
of \eqref{eq:sievemodel} involving such a prime already
vanish by \eqref{eq:sieveR}.

For clarity, the two local conditions (1) and (2) in
\cite{IwLS} hold with dimension one and absolute constants.
For $2\le u<v$,
\[
   \prod_{u\le p<v}(1-g(p))^{-1}
      \le\frac{\log v}{\log u}\left(1+O(1/\log u)\right),
 \qquad
   \sum_{u\le p<v}\sum_{a\ge2}g(p^a)\ll\frac1{\log(3u)} .
\]
The first follows from Mertens' product formula with its
usual remainder and the second from summing $1/(p(p-1))$.
For any fixed $\alpha>0$, uniformly for $q\sim Q$,
\begin{equation}\label{eq:Mertens}
       V_q(X^\alpha)
       =(1+o(1))\frac{q}{\ph(q)}
                    \frac{e^{-\gamma}}{\alpha\log X}.
\end{equation}
Indeed, only a bounded number of primes dividing $q$ can
be at least $X^\alpha$. Here $\gamma$ is Euler's constant.

\subsect{Uniform control of the remainders}
For each of the finitely many coefficient pairs in
\eqref{eq:sievemodel}, Theorem~\ref{th:bilin} and
\eqref{eq:sieveR} bound the sum over $q\sim Q$ of the
maximum over $a,I$ of its absolute contribution by
$O(X^{1-c_0})$ for some $c_0>0$. The divisibility condition
on $n$ can be put in the common coefficient. We use only
two choices of $w$ below. For both, except on
$O(Q X^{-c_0/2})$ moduli, all remainders are
$O(X^{1-c_0/2}/Q)$ uniformly in $a,I$. If
$\delta<\min(c_0/3,(1-\omega)/2)$ and
$|I|\ge X^{1-\delta}$, this is $o(B_q(I))$.
Changing the convention at the two endpoints also has
negligible cost.

\subsect{The two sieve functions}
For the upper bound take $w=\sqrt D$, so that
$s_0=2$ and $F_{\rm lin}(2)=e^\gamma$.
The number of primes smaller than $w$ in the class is at most
$1+w/q$, which is negligible here. By \eqref{eq:upper}
and \eqref{eq:Mertens} the coefficient of $B_q(I)$ is at most
\[
               \frac2{\cD-2\sigma}+O(\rho)+o_\rho(1).
\]
Choose $\sigma$ and then $\rho$ sufficiently small in terms
of the given parameters. This proves \eqref{eq:primebound}.

For the lower bound take $w=X^z$, first making $\sigma$
small enough that $2z<\cD-2\sigma$. Then
$2<s_0<3$ and
$f_{\rm lin}(s_0)=2e^\gamma\log(s_0-1)/s_0$. By
\eqref{eq:lower} and \eqref{eq:Mertens} the coefficient is
at least
\[
       \frac2{\cD-2\sigma}
         \log\left(\frac{\cD-2\sigma}z-1\right)
                    -O(\rho)-o_\rho(1).
\]
Removing the possible integer one costs at most one.
The continuity of the displayed expression in $\sigma$
at zero gives Theorem~\ref{th:rough}.
At $z=1/3$ the only way to have three prime factors is
to have equality at $X$ and all three primes equal to
$X^{1/3}$.

\subsect{Optimizing the level}
Put $u=1-\omega$. The gain in the sieve exponent from
using the $2j$-th moment is
\[
              g_j=\frac{(j+1)u-1}{j(j-1)}\qquad(j\ge2).
\]
The sign of $g_j-g_{j+1}$ is the sign of $(j+3)u-2$.
This gives \eqref{eq:k} and the value $\cD=u+g_k$.
On $2/(k+3)\le u\le2/(k+2)$ the linear function $g_k$
agrees at both endpoints with $u^2/(4-6u)$. The latter
is convex for $0<u\le1/2$. Consequently
\[
    \cD\ge u+\frac{u^2}{4-6u},
      \qquad
    \frac2{\cD}\le\frac2u-\frac2{4-5u}.
\]
This proves \eqref{eq:curve} and completes
Theorem~\ref{th:BT}. \hfill$\square$

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
research, proofs, writing, literature searches and internal
reviews. The proofs are proposed arguments. No part is
claimed to have been verified and understood by a human.

The accompanying file \texttt{Axes.lean} uses Lean~4.35.0
and Mathlib at commit
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
It checks selected finite and algebraic steps. These include the
iterated Cauchy--Schwarz inequality for variables occurring
at two indices (\texttt{pair\_contraction}), the local test at a
prime in Section~\ref{sec:switch}, scale comparisons, absorption
and the inequality between the sieve coefficients
(\texttt{coefficient}). The twenty axiom checks use only
subsets of \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The Python file \texttt{axes\_checks.py}
tests finite instances with exact arithmetic, including the
two zero-residue terms and the entries of Table~\ref{tab:values}.
The analytic estimates, the induction for the moments and the
application of the sieve are proved only in the text.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}